\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Normal bimodule maps on dense subalgebras extend to operator valued weights, but not always with the same finite part: an answer to a question of Haagerup},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fn}{\mathfrak n}
\newcommand{\cT}{\mathcal T}
\newcommand{\cK}{\mathcal K}
\newcommand{\eps}{\varepsilon}
\newcommand{\vnt}{\mathbin{\overline{\otimes}}}
\newcommand{\lin}{\operatorname{span}}

\title{Normal bimodule maps on dense subalgebras\\ extend to operator valued weights,\\ but not always with the same finite part:\\ an answer to a question of Haagerup}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(N\subseteq M\) be von Neumann algebras, let \(\fm\) be a \(\sigma\)-weakly dense \(*\)-subalgebra of \(M\) that is spanned by its positive elements, and let \(S\colon\fm\to N\) be a linear map that
satisfies \(S(axb)=aS(x)b\) for \(a,b\in N\) and respects the suprema of bounded increasing nets on which it is bounded. Haagerup asked in 1979 (Problem~2.11 in the
first part of \emph{Operator valued weights in von Neumann algebras}, p.~191) whether \(S\) is the finite part of a normal operator valued weight from \(M\) to~\(N\). We prove that \(S\) always extends to a normal semifinite
operator valued weight and that there is a largest extension. Its finite part is \(\fm\) if and only if the set of all positive \(x\in\fm\) with \(S(x)\le1\) is
\(\sigma\)-weakly closed in~\(M\). For a given \(M\) this holds for all \(N\) and \(S\) if and only if \(M\) is finite, and for a given \(N\) it holds for all \(M\) and
\(S\) if and only if \(N\) has finite dimension. So the answer to the question is no in general, already for \(\ell^\infty\subseteq B(\ell^2)\). We also show that every normal subadditive
weight on \(M\) is \(\sigma\)-weakly lower semicontinuous if and only if \(M\) is finite. Haagerup asked in 1975 whether this is true for all~\(M\). Bikchentaev gave a positive answer for commutative and for finite atomic algebras, and Choi and Jo have recently found a counterexample on \(B(\ell^2)\).
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}

Let \(N\subseteq M\) be von Neumann algebras with the same unit. An operator valued weight from \(M\) to \(N\) is an unbounded version of a conditional
expectation. Its values belong to the \emph{extended positive part} \(\hat N_+\) of~\(N\). This is the set of all additive, homogeneous and lower
semicontinuous functions \(N_*^+\to[0,\infty]\), and it contains~\(N_+\). An \emph{operator valued weight} is an additive and homogeneous map
\(T\colon M_+\to\hat N_+\) with \(T(a^*xa)=a^*T(x)a\) for \(a\in N\). It is \emph{normal} if it respects the suprema of bounded increasing nets. These
notions are due to Haagerup \cite{Haa79a}. The books of Str\u{a}til\u{a} \cite[pp.~99--158]{Str20} and Takesaki \cite[Section~IX.4]{Tak03} give accounts of the theory. The elements \(x\in M_+\) with \(T(x)\in N_+\) span a \(*\)-subalgebra \(\fm_T\) of~\(M\), and \(T\) defines a
linear map \(\dot T\colon\fm_T\to N\). We call it the \emph{finite part} of~\(T\). If \(\fm_T\) is \(\sigma\)-weakly dense in \(M\), then \(T\) is called \emph{semifinite}.

Let \(\fm\) be a \(\sigma\)-weakly dense \(*\)-subalgebra of \(M\) that is spanned by \(\fm_+=\fm\cap M_+\) and satisfies \(N\fm\subseteq\fm\) and
\(\fm N\subseteq\fm\). Let \(S\colon\fm\to N\) be a linear map with the following two properties.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item\label{P1} \(S(axb)=aS(x)b\) for \(x\in\fm\) and \(a,b\in N\).
\item\label{P2} If \((x_i)\) is an increasing net in \(\fm_+\) for which the norms of the elements \(x_i\) and \(S(x_i)\) are bounded, then the supremum \(x\) of the net
belongs to \(\fm\), and \(S(x)=\sup_iS(x_i)\).
\end{enumerate}
The finite part \(\dot T\colon\fm_T\to N\) of a normal semifinite operator valued weight has these properties. Haagerup had met such maps in the literature as ``generalized conditional expectations'', and he wanted to know under which conditions
they can be extended to normal operator valued weights. He asked \cite[Problem~2.11, p.~191]{Haa79a}: is there for every \(S\) with the properties \ref{P1} and \ref{P2} a normal operator valued weight \(T\) with \(\dot T=S\), and is it unique? The condition \(\dot T=S\) includes the equality \(\fm_T=\fm\).

The answer to the second question is yes, and this is known: it is \cite[Corollary~4.6]{Zsi22}, due to Zsid\'o. The argument is also contained in Takesaki's book, in the proof of \cite[Lemma~IX.4.21~(ii)]{Tak03}.
Zsid\'o proves more \cite[Theorem~4.5]{Zsi22}: if two normal semifinite operator valued weights \(T\) and \(T_1\) satisfy \(\fm_T\subseteq\fm_{T_1}\) and agree on \(\fm_T\cap M_+\), then \(T_1\le T\). Lemma~\ref{l:compare} gives a short proof. For \(N=\CC\) the answer to the first question is also yes, because by Lemma~\ref{l:hereditary} the function that is equal to \(S\) on \(\fm_+\) and
\(\infty\) on \(M_+\setminus\fm_+\) is a normal weight. This paper deals with the first question for arbitrary~\(N\).

\subsection{Results}\label{sec:results}

We write \(F\le E\) for two operator valued weights if \(F(x)\le E(x)\) for all \(x\in M_+\).

\begin{maintheorem}\label{thm:A}
Let \(S\colon\fm\to N\) have the properties \ref{P1} and \ref{P2}. There is a normal semifinite operator valued weight \(E\) from \(M\) to \(N\) such that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{A1} \(\fm\subseteq\fm_E\), and \(\dot E=S\) on \(\fm\);
\item\label{A2} if \(F\) is a normal operator valued weight from \(M\) to \(N\) with \(\fm\subseteq\fm_F\) and \(\dot F=S\) on \(\fm\), then \(F\le E\), and
\(F(x)=E(x)\) for all \(x\in\fm_E\cap M_+\);
\item\label{A3} an element \(x\in M_+\) belongs to \(\fm_E\) if and only if there is an increasing net \((f_i)\) of projections in \(N\) with the supremum~\(1\) such
that \(f_ixf_i\in\fm\) for all \(i\) and the norms of the elements \(S(f_ixf_i)\) are bounded. In this case \(E(x)\) is the strong limit of these elements.
\end{enumerate}
\end{maintheorem}

In \ref{A3} the elements \(f_ixf_i\) converge to~\(x\), but in general they do not increase, and they do not lie below~\(x\). So one cannot conclude from
\ref{P2} that \(x\in\fm\). The proof of \ref{A2} does not use that \(F\) is normal.

\begin{maintheorem}\label{thm:B}
Let \(S\) and \(E\) be as in Theorem~\textup{\ref{thm:A}}. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item\label{B1} There is a normal operator valued weight \(T\) from \(M\) to \(N\) with \(\dot T=S\).
\item\label{B2} \(\fm_E=\fm\).
\item\label{B3} The set \(\{x\in\fm_+:S(x)\le1\}\) is \(\sigma\)-weakly closed in \(M\).
\end{enumerate}
In this case \(T=E\).
\end{maintheorem}

So the properties \ref{P1} and \ref{P2} are sufficient for an extension, but the finite part of the extension can be larger than~\(\fm\). The finite parts of the normal semifinite operator valued weights from \(M\) to \(N\) are exactly the positive maps \(S\) that satisfy \ref{P1} and~\ref{B3} (Remark~\ref{r:finiteparts}).

There can be other extensions of \(S\) than \(E\), even for \(N=\CC\). Such examples have been known since 1973; they are due to Connes (\cite[Exemple~8]{Con73}, quoted in \cite[Remark~3.2]{Zsi22}) and to Pedersen and Takesaki \cite[Proposition~7.8]{PT73}. Let \(A\) and \(B\) be closed densely defined operators on a Hilbert space \(H\), and let \(B\) be a proper extension of~\(A\). For \(x\in B(H)_+\) let
\(\varphi_A(x)\) be the square of the Hilbert--Schmidt norm of \(Ax^{1/2}\) if this operator is defined on all of \(H\) and is a Hilbert--Schmidt operator, and \(\infty\) otherwise. Then \(\varphi_A\) and \(\varphi_B\)
are normal semifinite weights on \(B(H)\) that agree on~\(\fm_{\varphi_A}\), but \(\varphi_B\ne\varphi_A\). So the finite part of \(\varphi_A\) has the two extensions \(\varphi_A\) and~\(\varphi_B\). In the example of Pedersen and Takesaki one can take for \(A\) and \(B\) the operator \(d/dt\) on \(L^2(0,2\pi)\) with the boundary conditions \(\zeta(0)=\zeta(2\pi)=0\) and \(\zeta(0)=\zeta(2\pi)\); they describe the two weights by the self-adjoint extensions \(A^*A\) and \(B^*B\) of \(-d^2/dt^2\).
Without the property \ref{P2} even less is true: there are two normal semifinite weights on \(B(H)\) with orthogonal supports that agree on a \(\sigma\)-weakly dense \(*\)-subalgebra, as van Daele has shown \cite[Theorem~3]{vD81}.

\begin{maintheorem}\label{thm:C}
For a map \(S\) with the properties \ref{P1} and \ref{P2} let \(E\) be the operator valued weight of Theorem~\textup{\ref{thm:A}}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{C1} If \(M\) is finite, or if \(N\) has finite dimension, then \(\fm_E=\fm\) for every map \(S\) with the properties \ref{P1} and~\ref{P2}.
\item\label{C2} If \(M\) is not finite, then there are a von Neumann subalgebra \(N\) of \(M\) with the same unit and a map \(S\) with the properties \ref{P1} and \ref{P2} for which \(\fm_E\ne\fm\).
\item\label{C3} If \(N\) has infinite dimension, then there are a von Neumann algebra \(M\supseteq N\) with the same unit and a map \(S\) with the properties \ref{P1} and \ref{P2} for which \(\fm_E\ne\fm\).
\end{enumerate}
\end{maintheorem}

So the answer to Haagerup's first question is no in general. For a given \(M\) it is yes for all \(N\) if and only if \(M\) is finite, and for a given \(N\) it is yes for all
\(M\) if and only if \(N\) has finite dimension.

The simplest counterexample is the following. Let \(N=\ell^\infty\) act on \(\ell^2\) by multiplication, let \(M=B(\ell^2)\), and let \((\delta_n)_{n\ge1}\) be
the canonical basis. Let \(\fn\) be the left ideal of all \(b\in M\) for which the vectors \(n\,b\delta_n\) are bounded and converge weakly to~\(0\), and let
\(\fm\) be the linear span of \(\fn^*\fn\). The map \(S(x)=(n^2\langle x\delta_n,\delta_n\rangle)_n\) on \(\fm\) has the properties \ref{P1} and~\ref{P2}, as we show in Section~\ref{sec:examples}. Let
\(b=\sum_n\frac1n\langle\,\cdot\,,\delta_n\rangle\delta_1\). Then \(n\,b\delta_n=\delta_1\) for all \(n\), so \(b\notin\fn\) and \(b^*b\notin\fm\). But
\(E(b^*b)=1\).

\subsection{Subadditive weights}\label{sec:subadditive}

There is a connection with an older question of Haagerup. Let \(w\colon M_+\to[0,\infty]\) be a function that is increasing, subadditive and homogeneous
and respects the suprema of bounded increasing nets. Is it \(\sigma\)-weakly lower semicontinuous? This is Problem~1.10 in \cite{Haa75}. Bikchentaev proved that the answer is yes if \(M\) is commutative \cite[Theorem~3.1]{Bik11}. He also gave a positive answer if \(M\) is finite and atomic, which means that \(M\) is a direct product of matrix algebras \cite[pp.~73--74]{Bik13}, and, for arbitrary atomic algebras, for the functions with \(w(x^*x)=w(xx^*)\) for all \(x\in M\) \cite[Theorem, p.~74]{Bik13}. Both results are right, but a lemma in their proofs has to be corrected (Remark~\ref{r:atomic}). In general the answer is no: Choi and Jo have
found a counterexample on \(B(\ell^2)\) \cite{CJ26}. The two other problems of \cite{Haa75} have been solved, Problem~2.7 by Choi \cite{Cho26} and Problem~1.11 by Blecher and Choi \cite{BC26}; there the answers are positive. Now let \(S\) have the properties \ref{P1} and~\ref{P2}. We define \(w(x)=\|S(x)\|\) for \(x\in\fm_+\)
and \(w(x)=\infty\) for all other \(x\in M_+\). By \ref{P2} and Lemma~\ref{l:hereditary} this function has all the properties in the question of 1975. It is \(\sigma\)-weakly lower
semicontinuous if and only if the condition \ref{B3} of Theorem~\ref{thm:B} is satisfied. So a counterexample to Problem~2.11 of \cite{Haa79a} is also a
counterexample to Problem~1.10 of \cite{Haa75}. By Theorem~\ref{thm:C}~\ref{C2} there is one on every algebra \(M\) that is not finite. This also follows from the example of Choi and Jo: such an algebra has a direct summand \(M_1\vnt B(\ell^2)\) with \(M_1\ne0\), and one composes their function with \(\omega\otimes\mathrm{id}\) for a normal state \(\omega\) on~\(M_1\).

\begin{maintheorem}\label{thm:D}
Let \(M\) be a von Neumann algebra. Every function \(w\colon M_+\to[0,\infty]\) that is increasing, subadditive and homogeneous and respects the suprema of bounded increasing nets is \(\sigma\)-weakly lower semicontinuous if and only if \(M\) is finite.
\end{maintheorem}

The new part is that all finite algebras have this property; that no other algebra has it can be seen from the example of Choi and Jo, as we have just explained. So both questions have a positive answer for the same algebras~\(M\), and Theorem~\ref{thm:C}~\ref{C1} for finite \(M\) is a consequence of Theorem~\ref{thm:D}.

\subsection{The idea of the proofs}

For Theorem~\ref{thm:A} we choose a faithful normal semifinite weight \(\varphi\) on \(N\) and look for the weight \(\psi=\varphi\circ E\) on~\(M\). We define \(\psi(x)\) as the
infimum of the numbers \(\sup_n\varphi(S(z_n))\), where \((z_n)\) runs through the bounded increasing sequences in \(\fm_+\) with \(x\le\sup_nz_n\). It is clear that \(\psi\)
is subadditive. To see that it is additive one cuts \(x\) with spectral projections of the element \(\sup_nS(z_n)\) of \(\hat N_+\). By Haagerup's existence
theorem \cite[Theorem~5.1]{Haa79b} we have \(\psi=\varphi\circ E\) with an operator valued weight \(E\) if the modular automorphism group of \(\psi\) extends that
of~\(\varphi\). At first we do not know anything about the modular group of~\(\psi\). But the definition of \(\psi\) gives the estimate
\[
\psi(y^*xy)\le\|\sigma_{i/2}^\varphi(y)\|^2\,\psi(x)\qquad(x\in M_+)
\]
for all \(y\in N\) that are entire for \(\sigma^\varphi\), and we show in Lemma~\ref{l:criterion} that this is enough. The reason is that a contractive unital
homomorphism of \(C^*\)-algebras respects the involution.

For Theorem~\ref{thm:D} let \((x_j)\) be a bounded sequence with \(w(x_j)\le1\) that converges strongly to~\(x\). If \(M\) has a finite trace, then there are large projections \(s\) for which a subsequence of \((sx_j^{1/2})\)
converges to \(sx^{1/2}\) in the norm. This does not give \(w(x^{1/2}sx^{1/2})\le1\) at once, because \(w(1)\) can be infinite. Suppose, to simplify, that there are projections \(g\) with \(w(g)<\infty\) for which the trace of \(1-g\) is as small as we like. Then we can choose \(s\) such that the elements \(sx_j^{1/2}\) and \(sx^{1/2}\) do not change
if we multiply them from the right by such projections~\(g\). For the projection onto the closure of the range of \(x^{1/2}(1-g)\) is equivalent to a subprojection of \(1-g\), and so its
trace is small. In the counterexample above this is impossible, because the range of \(b(1-f)\) is \(\CC\delta_1\) for every projection \(f\ne1\) in~\(\ell^\infty\).

\medskip
We have found neither an answer to Haagerup's first question nor the result on all finite algebras in Theorem~\ref{thm:D} in the literature. Theorems~\ref{thm:A} and~\ref{thm:B} and part~\ref{C3} of Theorem~\ref{thm:C} are also proved in Section~7.5 of the book \cite{MT26}, which has the same author. This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. No human has
checked it.

\section{Preliminaries}\label{sec:prelim}

\subsection{The extended positive part}

We use the terminology of \cite{Haa79a}. Let \(M\) act on a Hilbert space \(H\), and let \(\omega_\xi(y)=\langle y\xi,\xi\rangle\) for \(\xi\in H\). Every
\(m\in\hat N_+\) has a unique spectral resolution \cite[Lemma~1.4 and Theorem~1.5]{Haa79a}: there are exactly one projection \(p\in N\) and exactly one positive self-adjoint operator \(h\) on
\((1-p)H\), affiliated with \(N_{1-p}\), such that \(m(\omega_\xi)=\|h^{1/2}\xi\|^2\) for \(\xi\in D(h^{1/2})\) and \(m(\omega_\xi)=\infty\) for all other \(\xi\in H\). We write
\(m=h+\infty p\), and we denote by \(1_{[0,\lambda]}(m)\in N\) the spectral projection of \(h\) for the interval \([0,\lambda]\). It increases to \(1-p\) for
\(\lambda\to\infty\). If \(m(\omega)\le c\,\omega(1)\) for all \(\omega\in N_*^+\), then \(m\in N_+\) and \(m\le c\). For \(a\in N\) the element \(a^*ma\) is defined by
\((a^*ma)(\omega)=m(a\omega a^*)\), where \((a\omega a^*)(y)=\omega(a^*ya)\). An increasing net in \(\hat N_+\) has a supremum, which is formed pointwise.

A weight on \(N\) is called n.s.f.\ if it is normal, semifinite and faithful. A normal weight \(\varphi\) has exactly one additive and homogeneous extension
\(\varphi\colon\hat N_+\to[0,\infty]\) that respects the suprema of increasing nets \cite[Proposition~1.10]{Haa79a}. If \(\varphi\) is faithful and \(\varphi(m)<\infty\)
for an \(m=h+\infty p\), then \(n\varphi(p)\le\varphi(m)\) for all \(n\in\NN\), and so \(p=0\). Normal weights are \(\sigma\)-weakly lower semicontinuous, and
a weight \(\varphi\) is normal if \(\varphi(\sum_ix_i)=\sum_i\varphi(x_i)\) for every family in \(N_+\) with bounded finite partial sums
\cite[Theorem~1.8]{Haa75}. If \(T\) is a normal operator valued weight from \(M\) to \(N\) and \(\varphi\) is a normal weight on \(N\), then \(\varphi\circ T\) is a
normal weight on \(M\) \cite[Proposition~2.3]{Haa79a}. We write \(\fn_\varphi=\{a:\varphi(a^*a)<\infty\}\).

\begin{lemma}\label{l:compare}
Let \(E\) and \(F\) be operator valued weights from \(M\) to \(N\) with \(F(x)=E(x)\) for all \(x\in\fm_E\cap M_+\). Then \(F\le E\).
\end{lemma}

For normal semifinite \(E\) and \(F\) this is \cite[Theorem~4.5~(i)]{Zsi22}. The proof uses the argument of \cite[Lemma~IX.4.21~(ii)]{Tak03}.

\begin{proof}
Let \(x\in M_+\), \(E(x)=h+\infty p\) and \(g_n=1_{[0,n]}(E(x))\). The element \(E(g_nxg_n)=g_nE(x)g_n\) is bounded, and so it is equal to
\(F(g_nxg_n)=g_nF(x)g_n\). Let \(\omega\in N_*^+\) with \(E(x)(\omega)<\infty\). Then \(\omega(p)=0\), and the functionals \(g_n\omega g_n\) converge to \(\omega\) in the norm. Hence
\[
F(x)(\omega)\le\liminf_nF(x)(g_n\omega g_n)=\liminf_nE(x)(g_n\omega g_n)\le E(x)(\omega).\qedhere
\]
\end{proof}

\subsection{The map \texorpdfstring{\(S\)}{S} on smaller elements}

\begin{lemma}\label{l:hereditary}
Let \(S\colon\fm\to N\) have the property~\ref{P2}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If \(x\in\fm_+\), \(y\in M\) and \(0\le y\le x\), then \(y\in\fm\) and \(0\le S(y)\le S(x)\).
\item \(\fn=\{b\in M:b^*b\in\fm\}\) is a \(\sigma\)-weakly dense left ideal of \(M\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If \(x\in\fm_+\), then the elements \(0,x\) form an increasing net with the supremum~\(x\). So \(S(x)\ge S(0)=0\). Now let \(x\in\fm_+\) with \(\|x\|\le1\), let \(e\) be the support of~\(x\), and let
\[
A=\{r\in eMe:x^{1/2}rx^{1/2}\in\fm\}.
\]
This is a linear space that contains \(e\) and is closed under the involution. We show that \(A=eMe\).

\emph{\(A\) contains the limits of its bounded increasing nets, and it is closed in the norm.} Let \((r_i)\) be an increasing net in \(A\) with \(-ce\le r_i\le ce\) and with
the limit~\(r\). The elements \(x_i=x^{1/2}(r_i+ce)x^{1/2}\) of \(\fm_+\) increase, and \(S(x_i)\le2cS(x)\), because \(2cx-x_i\in\fm_+\). So by \ref{P2} their supremum
\(x^{1/2}rx^{1/2}+cx\) belongs to \(\fm\), and \(r\in A\). If \(r=\sum_nr_n\) with self-adjoint \(r_n\in A\) and \(\|r_n\|\le2^{-n}\), then
\(r+e=\sum_n(r_n+2^{-n}e)\) is a limit of this kind. Hence \(A\) is closed in the norm.

\emph{\(A\) is an algebra.} Let \(r\in A\) and \(b=x^{1/2}rx^{1/2}\in\fm\). We write \(1-(1-s)^n=s\,q_n(s)\) with a polynomial~\(q_n\). The element \(r\,xq_n(x)\,r^*\) belongs to \(A\), because
\(x^{1/2}(r\,xq_n(x)\,r^*)x^{1/2}=b\,q_n(x)\,b^*\in\fm\). For \(n\to\infty\) the elements \(xq_n(x)=1-(1-x)^n\) increase to~\(e\). So \(rr^*\in A\) for every \(r\in A\), and by polarization
\(A\) is an algebra.

By a theorem of Kadison \cite[Lemma~1]{Kad56} a \(C^*\)-algebra of operators on \(eH\) that contains the identity and the limits of its bounded increasing nets is a von Neumann algebra. So \(A\) is a von Neumann algebra on~\(eH\).
For \(a\in\fm\) we have \(x^{1/2}ax^{1/2}\in A\), because \(xax\in\fm\). Since \(\fm\) is dense in \(M\), it follows that \(x^{1/2}Mx^{1/2}\subseteq A\). So \(A\) contains \(e_nMe_n\) for all
projections \(e_n=1_{(1/n,\infty)}(x)\), and since \(e_n\to e\), we get \(A=eMe\).

If \(0\le y\le x\), then \(y^{1/2}=vx^{1/2}\) with a \(v\in M\). So \(y=x^{1/2}v^*vx^{1/2}\in\fm\), and \(S(x)-S(y)=S(x-y)\ge0\).

(b) If \(a\in M\) and \(b,c\in\fn\), then \((ab)^*ab\le\|a\|^2b^*b\) and \((b+c)^*(b+c)\le2b^*b+2c^*c\). So \(\fn\) is a left ideal by~(a). It contains \(x^{1/2}\) for
\(x\in\fm_+\), and so it contains~\(\fm\).
\end{proof}

\subsection{A criterion for operator valued weights}

Let \(\psi\) be an n.s.f.\ weight on \(M\) with the modular automorphism group~\(\sigma^\psi\). For \(z\in\CC\) let \(D(\sigma_z^\psi)\) be the set of all \(y\in M\) for which
\(t\mapsto\sigma_t^\psi(y)\) has a \(\sigma\)-weakly continuous extension to the closed strip between \(\RR\) and \(z+\RR\) that is analytic in the interior; its value at
\(z\) is \(\sigma_z^\psi(y)\). The operators \(\sigma_z^\psi\) are closed for the \(\sigma\)-weak topology, \(\sigma_{-z}^\psi\) is the inverse of \(\sigma_z^\psi\), and
\(\sigma_{z+w}^\psi=\sigma_z^\psi\sigma_w^\psi\) if \(z\) and \(w\) do not lie on different sides of~\(\RR\) \cite[p.~192]{Haa79a}. They are also multiplicative; for \(\sigma_{i/2}^\psi\) this follows from the last formula of \cite[Lemma~3.3]{Haa79a}. An element is \emph{entire} if it belongs to all
\(D(\sigma_z^\psi)\). By \cite[Lemma~3.3]{Haa79a}, applied to \(y^*\), we have for \(y\in M\) and \(k\ge0\)
\begin{equation}\label{e:right}
\psi(y^*xy)\le k^2\psi(x)\text{ for all }x\in M_+\iff y\in D(\sigma_{i/2}^\psi)\text{ and }\|\sigma_{i/2}^\psi(y)\|\le k .
\end{equation}

\begin{lemma}\label{l:criterion}
Let \(\varphi\) be an n.s.f.\ weight on \(N\), and let \(\psi\) be a normal semifinite weight on \(M\) such that
\begin{equation}\label{e:criterion}
\psi(y^*xy)\le\|\sigma_{i/2}^\varphi(y)\|^2\,\psi(x)
\end{equation}
for all \(x\in M_+\) and all \(y\in N\) that are entire for \(\sigma^\varphi\). Then there is a normal operator valued weight \(E\) from \(M\) to \(N\) with \(\varphi\circ E=\psi\).
\end{lemma}

By \eqref{e:right}, applied to \(\varphi\), the condition is also necessary. Haagerup uses this in the proof of \cite[Theorem~4.7]{Haa79a}.

\begin{proof}
First let \(\psi\) be faithful. We write \(\beta=\sigma^\varphi\) and \(\sigma=\sigma^\psi\). Let \(\cT\) be the set of the entire elements of~\(N\). It is a \(\sigma\)-weakly
dense \(*\)-subalgebra of \(N\) with \(1\in\cT\), and the maps \(\beta_z\) are automorphisms of the algebra \(\cT\) with \(\beta_z(y)^*=\beta_{\bar z}(y^*)\).

By \eqref{e:right} we have \(\cT\subseteq D(\sigma_{i/2})\) and \(\|\sigma_{i/2}(y)\|\le\|\beta_{i/2}(y)\|\) for \(y\in\cT\). So \(\pi(a)=\sigma_{i/2}(\beta_{-i/2}(a))\) defines a
homomorphism \(\pi\colon\cT\to M\) with \(\pi(1)=1\) and \(\|\pi(a)\|\le\|a\|\). It extends to the norm closure of \(\cT\), which is a \(C^*\)-algebra. If \(\omega\) is a
state on \(M\), then \(\omega\circ\pi\) is a functional with the norm at most \(1\) and with the value \(1\) at~\(1\), and so it is a state. Hence \(\pi(a^*)=\pi(a)^*\). Let
\(y\in\cT\). For \(a=\beta_{i/2}(y^*)\) we have \(a^*=\beta_{-i/2}(y)\), and the equation \(\pi(a)^*=\pi(a^*)\) becomes
\[
\sigma_{-i/2}(y)=\sigma_{i/2}(y^*)^*=\sigma_{i/2}(\beta_{-i}(y)).
\]
We apply \(\sigma_{-i/2}\) to both sides. It follows that \(y\in D(\sigma_{-i})\) and \(\sigma_{-i}(y)=\beta_{-i}(y)\) for all \(y\in\cT\). This is also true for all \(y\in D(\beta_{-i})\). For
the elements \(y_n=(n/\pi)^{1/2}\int e^{-nt^2}\beta_t(y)\,dt\) belong to~\(\cT\), we have \(y_n\to y\) and \(\beta_{-i}(y_n)\to\beta_{-i}(y)\) \(\sigma\)-weakly, and
\(\sigma_{-i}\) is closed. So the analytic generator \(\sigma_{-i}\) extends the analytic generator~\(\beta_{-i}\). By \cite[Lemma~4.4]{Haa79a} this implies
\(\sigma_t(y)=\beta_t(y)\) for all \(y\in N\) and \(t\in\RR\). By \cite[Theorem~5.1]{Haa79b} there is a faithful normal semifinite operator valued weight \(E\) from \(M\) to \(N\) with \(\varphi\circ E=\psi\).

In general let \(p\) be the largest projection in \(M\) with \(\psi(p)=0\). Then \(Mp=\{x\in M:\psi(x^*x)=0\}\). For \(y\in\cT\) we have \(\psi(y^*py)=0\) by
\eqref{e:criterion}, and so \(py=pyp\). Since \(\cT\) is a dense \(*\)-subalgebra, \(p\) commutes with~\(N\). Let \(c=1-p\), and let \(z\) be the projection in the centre
of \(N\) for which \(\kappa(y)=yc\) is an isomorphism of \(Nz\) onto~\(Nc\). We have \(\psi(x)=\psi(cxc)\) for \(x\in M_+\). The restriction of \(\psi\) to \(cMc\) is n.s.f.,
and together with the weight \(\varphi\circ\kappa^{-1}\) on the subalgebra \(Nc\) of \(cMc\) it satisfies~\eqref{e:criterion}. So the first part of the proof gives an operator valued weight \(E_c\) from \(cMc\) to \(Nc\)
with \(\varphi\circ\kappa^{-1}\circ E_c=\psi\) on \((cMc)_+\). Then \(E(x)=\kappa^{-1}(E_c(cxc))\) is a normal operator valued weight from \(M\) to \(N\) with \(\varphi\circ E=\psi\).
\end{proof}

\begin{remark}\label{r:existence}
Haagerup's proof of the existence theorem uses crossed products. Falcone and Takesaki \cite[Theorem~2.1]{FT99} and Takesaki's book \cite[Theorem~IX.4.18]{Tak03} prove the theorem
without crossed products. One step of their proof uses the following lemma \cite[Lemma~2.3]{FT99}, \cite[Lemma~IX.4.20]{Tak03}: if \(\psi\) is an n.s.f.\ weight on~\(M\), then a sequence \((a_n)\) in~\(M\) satisfies
\begin{equation}\label{e:ftlemma}
\psi(x)=\sum_n\psi(a_nxa_n^*)\qquad(x\in M_+)
\end{equation}
if and only if \(a_n\in D(\sigma_{-i/2}^\psi)\) for all \(n\) and \(\sum_n\sigma_{-i/2}^\psi(a_n)^*\sigma_{-i/2}^\psi(a_n)=1\). In the GNS representation of \(\psi\), with the canonical map \(\Lambda\) and the modular conjugation \(J\), we have
\(\psi(a_ny^*ya_n^*)=\|\sigma_{-i/2}^\psi(a_n)J\Lambda(y)\|^2\) for \(a_n\in D(\sigma_{-i/2}^\psi)\) and \(\psi(y^*y)<\infty\) \cite[Lemma~3.3]{Haa79a}. So the second condition says that all \(a_n\) belong to
\(D(\sigma_{-i/2}^\psi)\) and that \eqref{e:ftlemma} holds for all \(x\) with \(\psi(x)<\infty\). It does not imply \eqref{e:ftlemma} for the other~\(x\). For let \(A\subset B\) be operators and \(\varphi_A\), \(\varphi_B\) weights as in
Section~\ref{sec:results}, let \(B\) be injective (for example, take \(1+d/dt\) in the place of \(d/dt\) there), and let \(\psi(x)=\varphi_A(x_{11})+\varphi_B(x_{22})\) for the positive \(2\times2\) matrices \(x\) over \(B(H)\). For the matrix units \(a_1=e_{21}\) and \(a_2=e_{22}\) we have
\[
\psi(a_1xa_1^*)+\psi(a_2xa_2^*)=\varphi_B(x_{11})+\varphi_B(x_{22})\le\psi(x),
\]
with equality if \(\psi(x)<\infty\). By \eqref{e:right}, applied to \(a_1^*\) and \(a_2^*\), the second condition is satisfied. But for a unit vector \(\eta\in D(B)\) that is not in \(D(A)\) and the projection \(x\) onto
\(\CC(\eta,0)\) the left side is \(\|B\eta\|^2\), and \(\psi(x)=\infty\). The proof of the theorem uses the lemma in this direction for a weight on \(M\) that need not be bounded, and for all \(x\in M_+\) \cite[p.~332]{FT99}, \cite[p.~226]{Tak03}. So it needs a further argument for the \(x\) with \(\psi(x)=\infty\). The theorem itself is not affected, because Haagerup's proof does not use the lemma. A proof without crossed products that does not use
the lemma is given in \cite[Section~7.4]{MT26}.
\end{remark}

\section{The largest extension}\label{sec:extension}

In this section \(S\colon\fm\to N\) is a map with the properties \ref{P1} and~\ref{P2}, and \(\fn\) is the left ideal of Lemma~\ref{l:hereditary}. Since \(N\fm\subseteq\fm\) and \(\fm N\subseteq\fm\), we have \(\fn N\subseteq\fn\). We prove
Theorem~\ref{thm:A}. First we show how an element of \(\fm\) can be cut out of the supremum of a sequence in \(\fm_+\) on which \(S\) is not bounded.

\begin{lemma}\label{l:cut}
Let \(\varphi\) be an n.s.f.\ weight on \(N\), let \((z_n)\) be a bounded increasing sequence in \(\fm_+\) with the supremum \(z\), and suppose that
\(c=\sup_n\varphi(S(z_n))\) is finite. Let \(m\in\hat N_+\) be the supremum of the elements \(S(z_n)\), and let \(f_\lambda=1_{[0,\lambda]}(m)\) for \(\lambda>0\).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \(\varphi(1-f_\lambda)\le c/\lambda\), and \(f_\lambda\) increases to \(1\) for \(\lambda\to\infty\).
\item If \(y\in M\) and \(0\le y\le z\), then \(f_\lambda yf_\lambda\in\fm\) and \(S(f_\lambda yf_\lambda)\le f_\lambda mf_\lambda\le\lambda\).
\item If \(y\in\fm\) and \(0\le y\le z\), then \(\varphi(S(y))\le c\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have \(\varphi(m)=c<\infty\). So \(m\) is a positive self-adjoint operator, without the value \(\infty\), and \(\lambda(1-f_\lambda)\le m\).

(b) The elements \(S(f_\lambda z_nf_\lambda)=f_\lambda S(z_n)f_\lambda\) increase to \(f_\lambda mf_\lambda\le\lambda\). So by \ref{P2} \(f_\lambda zf_\lambda\in\fm\) and
\(S(f_\lambda zf_\lambda)=f_\lambda mf_\lambda\). The statement for \(y\) follows from Lemma~\ref{l:hereditary}.

(c) By (b) \(\varphi(f_\lambda S(y)f_\lambda)\le\varphi(f_\lambda mf_\lambda)\le\varphi(m)=c\). For \(\lambda\to\infty\) we get the claim, because \(\varphi\) is
lower semicontinuous.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Zorn's lemma there is a family \((\omega_j)\) in \(N_*^+\) whose supports \(q_j\) are mutually orthogonal and have the sum~\(1\). Then \(\varphi=\sum_j\omega_j\) is an n.s.f.\ weight on~\(N\). For \(x\in M_+\) let
\[
\psi(x)=\inf\,\sup_n\,\varphi(S(z_n)),
\]
where the infimum is taken over all bounded increasing sequences \((z_n)\) in \(\fm_+\) with \(x\le\sup_nz_n\); it is \(\infty\) if there is no such sequence. We show in
four steps that \(\psi\) is a normal semifinite weight. By Lemma~\ref{l:cut}~(c)
\begin{equation}\label{e:onm}
\psi(x)=\varphi(S(x))\qquad(x\in\fm_+).
\end{equation}
Clearly \(\psi(\lambda x)=\lambda\psi(x)\) for \(\lambda\ge0\), \(\psi(x+y)\le\psi(x)+\psi(y)\), and \(\psi(x)\le\psi(y)\) if \(x\le y\).

\emph{Step 1: \(\psi(x)+\psi(y)\le\psi(x+y)\).} Let \((z_n)\) be a bounded increasing sequence in \(\fm_+\) with \(x+y\le z=\sup_nz_n\) and
\(c=\sup_n\varphi(S(z_n))<\infty\). We use the element \(m\) and the projections \(f_\lambda\) of Lemma~\ref{l:cut}. By part (b) of the lemma
\[
\varphi(S(f_\lambda xf_\lambda))+\varphi(S(f_\lambda yf_\lambda))\le\varphi(f_\lambda mf_\lambda)\le c .
\]
Let \(g_\lambda=1-f_\lambda\). The elements \(g_\lambda z_ng_\lambda\) of \(\fm_+\) increase to \(g_\lambda zg_\lambda\ge g_\lambda xg_\lambda\). So
\(\psi(g_\lambda xg_\lambda)\le\varphi(g_\lambda mg_\lambda)=c-\varphi(f_\lambda mf_\lambda)\), and this tends to \(0\) for \(\lambda\to\infty\). For \(\eps>0\) we have
\(x\le(1+\eps)f_\lambda xf_\lambda+(1+\eps^{-1})g_\lambda xg_\lambda\), and hence
\[
\psi(x)\le(1+\eps)\,\varphi(S(f_\lambda xf_\lambda))+(1+\eps^{-1})\,\varphi(g_\lambda mg_\lambda).
\]
The same is true for~\(y\). We add the two inequalities. For \(\lambda\to\infty\) and then \(\eps\to0\) we get \(\psi(x)+\psi(y)\le c\). The infimum of these numbers \(c\) is \(\psi(x+y)\).

In the next two steps we use the functions \(h_t(s)=s(1+ts)^{-1}\) with \(t>0\). As in the proof of \cite[Lemma~1.3]{Haa75}, they serve to make increasing sequences bounded. They are operator monotone, and since \(0\le h_t(s)\le s\), they map \(\fm_+\) into~\(\fm_+\) by Lemma~\ref{l:hereditary}.

\emph{Step 2: if \(x=\sum_{k=1}^\infty x_k\) with \(x_k\in M_+\), then \(\psi(x)\le\sum_k\psi(x_k)\).} We may suppose that the right side is finite. Let \(\delta>0\). We choose bounded increasing
sequences \((z_{k,n})_n\) in \(\fm_+\) with \(x_k\le\sup_nz_{k,n}\) and \(\varphi(S(z_{k,n}))\le\psi(x_k)+2^{-k}\delta\). The elements
\(w_n=h_t(z_{1,n}+\dots+z_{n,n})\) of \(\fm_+\) increase, \(w_n\le1/t\), and \(\varphi(S(w_n))\le\sum_k\psi(x_k)+\delta\). Moreover
\(\sup_nw_n\ge h_t(x_1+\dots+x_l)\) for all~\(l\). So \(\sup_nw_n\ge h_t(x)\ge(1+t\|x\|)^{-1}x\), and hence \(\psi(x)\le(1+t\|x\|)(\sum_k\psi(x_k)+\delta)\). The claim
follows for \(t\to0\) and \(\delta\to0\).

\emph{Step 3: if \(\psi(x)=0\), then \(x\in\fm\) and \(S(x)=0\).} For every \(k\) there is a sequence \((z_n)\) as in the definition of \(\psi(x)\) with
\(\sup_n\varphi(S(z_n))\le4^{-k}\). Lemma~\ref{l:cut} with \(\lambda=2^{-k}\) gives a projection \(e_k\in N\) with \(\varphi(1-e_k)\le2^{-k}\) such that \(y_k=e_kxe_k\) belongs to
\(\fm\) and \(\|S(y_k)\|\le2^{-k}\). Since \(\varphi\) is faithful and lower semicontinuous, \(0\) is the only \(\sigma\)-weak limit point of the sequence \((1-e_k)\). So
\(e_k\to1\) and \(y_k\to x\) strongly. By \ref{P2} the supremum \(w_k\) of the elements \(h_1(y_k+\dots+y_n)\), \(n\ge k\), belongs to \(\fm\), and
\(\|S(w_k)\|\le2^{1-k}\). We have \(h_1(y_j)\le w_k\) for \(j\ge k\), and so \(h_1(x)\le w_k\) for all~\(k\). Hence \(h_1(x)\in\fm\) and \(S(h_1(x))=0\) by Lemma~\ref{l:hereditary}. Since
\(x\le(1+\|x\|)h_1(x)\), the claim follows.

\emph{Step 4: \(\psi\) is a normal semifinite weight.} By Step~1 it is a weight. For the normality it is enough to show that \(\psi(x)\le\sum_i\psi(x_i)\) if \(x\) is the sum of a
family \((x_i)\) in \(M_+\). Suppose that the right side is finite. Then \(\psi(x_i)\ne0\) only for countably many~\(i\). By Step~3 and \ref{P2} the sum \(x'\) of the
other \(x_i\) belongs to \(\fm\), and \(S(x')=0\). So the claim follows from Step~2. The left ideal \(\fn_\psi\) contains the products \(ba\) with \(b\in\fn\) and
\(a\in\fn_\varphi\), because \(\psi(a^*b^*ba)=\varphi(a^*S(b^*b)a)<\infty\) by~\eqref{e:onm}. These products are \(\sigma\)-weakly total in~\(M\). So \(\psi\) is semifinite.

\emph{The operator valued weight.} Let \(y\in N\) be entire for \(\sigma^\varphi\) and \(k=\|\sigma_{i/2}^\varphi(y)\|\). If \(x\le\sup_nz_n\) with \(z_n\in\fm_+\) as above, then
\(y^*xy\le\sup_ny^*z_ny\), and \(\varphi(S(y^*z_ny))=\varphi(y^*S(z_n)y)\le k^2\varphi(S(z_n))\) by~\eqref{e:right}. So \(\psi(y^*xy)\le k^2\psi(x)\). By
Lemma~\ref{l:criterion} there is a normal operator valued weight \(E\) from \(M\) to \(N\) with \(\varphi\circ E=\psi\).

Let \(x\in\fm_+\). We let \(N\) act on the Hilbert space \(H_\varphi\) of the GNS representation of \(\varphi\), and we write \(\Lambda(a)\in H_\varphi\) for the vector of
\(a\in\fn_\varphi\). By \eqref{e:onm}
\[
E(x)(\omega_{\Lambda(a)})=\varphi(a^*E(x)a)=\psi(a^*xa)=\varphi(a^*S(x)a)=\langle S(x)\Lambda(a),\Lambda(a)\rangle .
\]
The vectors \(\Lambda(a)\) are dense in \(H_\varphi\), and \(E(x)\) is lower semicontinuous. So \(E(x)(\omega_\xi)\le\langle S(x)\xi,\xi\rangle\) for all \(\xi\in H_\varphi\). Hence \(E(x)\) is
bounded, and by continuity \(E(x)=S(x)\). This proves~\ref{A1}, and \(E\) is semifinite.

\emph{The projections.} Let \(x\in\fm_E\cap M_+\). For every \(j\) we have \(\psi(q_jxq_j)=\varphi(q_jE(x)q_j)=\omega_j(E(x))<\infty\). So there is a bounded increasing
sequence \((z_n)\) in \(\fm_+\) with \(q_jxq_j\le\sup_nz_n\) and \(\sup_n\varphi(S(z_n))<\infty\). We can replace \(z_n\) by \(q_jz_nq_j\), because
\(\varphi(q_jbq_j)=\omega_j(b)\le\varphi(b)\) for \(b\in N_+\). Then the projections \(f_\lambda\) of Lemma~\ref{l:cut} commute with \(q_j\), and
\(f_\lambda q_jxq_jf_\lambda\in\fm\). So the projections \(g=q_jf_n\) with \(n\in\NN\) satisfy \(x^{1/2}g\in\fn\), and they increase to~\(q_j\). The sums \(f\) of finitely many such projections \(g\) that belong to
different indices \(j\) form an increasing net with the supremum~\(1\). For every \(f\) we have \(x^{1/2}f\in\fn\), and so \(fxf\in\fm\) and
\(S(fxf)=E(fxf)=fE(x)f\le\|E(x)\|\).

Conversely let \((f_i)\) be an increasing net of projections in \(N\) with the supremum~\(1\), and let \(f_ixf_i\in\fm\) and \(\|S(f_ixf_i)\|\le c\) for all~\(i\). For
\(\omega\in N_*^+\) the functionals \(f_i\omega f_i\) converge to \(\omega\) in the norm. So
\[
E(x)(\omega)\le\liminf_iE(x)(f_i\omega f_i)=\liminf_i\omega(E(f_ixf_i))=\liminf_i\omega(S(f_ixf_i))\le c\,\omega(1).
\]
Hence \(x\in\fm_E\), and \(S(f_ixf_i)=f_iE(x)f_i\) converges strongly to \(E(x)\). This proves~\ref{A3}.

\emph{The other extensions.} Let \(F\) be as in \ref{A2}, let \(x\in\fm_E\cap M_+\), and let \((f_i)\) be as in~\ref{A3}. For \(\omega\in N_*^+\)
\[
F(x)(\omega)\le\liminf_iF(x)(f_i\omega f_i)=\liminf_i\omega(F(f_ixf_i))=\liminf_i\omega(S(f_ixf_i))=\omega(E(x)).
\]
So \(F(x)\) is bounded, and \(F(x)=\lim_if_iF(x)f_i=\lim_iS(f_ixf_i)=E(x)\). By Lemma~\ref{l:compare} \(F\le E\).
\end{proof}

\section{Extensions with the same finite part, and finite algebras}\label{sec:same}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
\ref{B1}\(\Rightarrow\)\ref{B2}. By Theorem~\ref{thm:A}~\ref{A2} \(T\) and \(E\) agree on \(\fm_E\cap M_+\). So \(\fm_E\subseteq\fm_T=\fm\). It follows that \(T\) and \(E\) have the same
finite part, and Lemma~\ref{l:compare} gives \(T\le E\) and \(E\le T\).

\ref{B2}\(\Rightarrow\)\ref{B1} is clear with \(T=E\).

\ref{B2}\(\Rightarrow\)\ref{B3}. For \(\omega\in N_*^+\) the function \(x\mapsto E(x)(\omega)\) is a normal weight on~\(M\). So the set of all \(x\in M_+\) with \(E(x)(\omega)\le\omega(1)\) is
\(\sigma\)-weakly closed. The set in \ref{B3} is the intersection of these sets.

\ref{B3}\(\Rightarrow\)\ref{B2}. Let \(x\in\fm_E\cap M_+\), let \((f_i)\) be as in Theorem~\ref{thm:A}~\ref{A3}, and let \(\|S(f_ixf_i)\|\le c\) for all \(i\) with a \(c>0\). The elements
\(c^{-1}f_ixf_i\) belong to the set in \ref{B3}, and they converge to~\(c^{-1}x\). So \(x\in\fm\).
\end{proof}

\begin{remark}\label{r:finiteparts}
Let \(S\colon\fm\to N\) be a positive linear map with the property \ref{P1} that satisfies the condition \ref{B3} of Theorem~\ref{thm:B}. Then it has the property~\ref{P2}. For let \((x_i)\) be a net as in \ref{P2} with the
supremum~\(x\), let \(b=\sup_iS(x_i)\), \(\eps>0\) and \(a=(b+\eps)^{-1/2}\). We have \(S(ax_ia)=aS(x_i)a\le1\), and \(ax_ia\to axa\). So \(axa\in\fm\) and \(S(axa)\le1\). Hence
\(x\in\fm\) and \(S(x)\le b+\eps\) for all \(\eps>0\). Since \(S\) is positive, \(S(x)\ge b\). So the finite parts of the normal semifinite operator valued weights from \(M\) to \(N\) are exactly
the positive linear maps on subalgebras \(\fm\) as in Section~\ref{sec:intro} that satisfy \ref{P1} and~\ref{B3}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:C}~\ref{C1}]
Let \(x\in\fm_E\cap M_+\), and let \((f_i)\) be as in Theorem~\ref{thm:A}~\ref{A3}. We have to show that \(x\in\fm\). If \(N\) has finite dimension, then \(f_i=1\) for large~\(i\), and so \(x\in\fm\).

If \(M\) is finite, then the function \(w\) of Section~\ref{sec:subadditive} is \(\sigma\)-weakly lower semicontinuous by Theorem~\ref{thm:D}, which is proved below without Theorem~\ref{thm:C}~\ref{C1}. So the condition
\ref{B3} of Theorem~\ref{thm:B} is satisfied, and \(\fm_E=\fm\).
\end{proof}

If \(N\) is contained in the centre of \(M\), then also \(\fm_E=\fm\) for all~\(S\). For then the elements \(f_ixf_i=xf_i\) increase to~\(x\).

\begin{proof}[Proof of Theorem~\ref{thm:D}]
If \(M\) is not finite, then by Theorem~\ref{thm:C}~\ref{C2} and Theorem~\ref{thm:B} there is a map \(S\) for which the function \(w\) of Section~\ref{sec:subadditive} is not \(\sigma\)-weakly lower semicontinuous.

Let \(M\) be finite, and let \(W=\{x\in M_+:w(x)\le1\}\). This set is convex. With \(x\) it contains all \(y\in M_+\) with \(y\le x\), and it contains the suprema of its bounded increasing nets. We show that it is
\(\sigma\)-weakly closed. For \(a\in M\) let \(l(a)\) be the projection onto the closure of the range of~\(a\).

First let there be a faithful normal tracial state \(\tau\) on~\(M\). On bounded sets the strong topology is given by the norm \(\|a\|_2=\tau(a^*a)^{1/2}\). Since \(W\) is convex, it is enough by the theorem of Krein and
\v{S}mulian to show that \(W\) contains the strong limit \(x\) of every bounded convergent sequence \((x_j)\) in~\(W\). Let \(b=x^{1/2}\) and \(b_j=x_j^{1/2}\). Then \(\|b_j-b\|_2\to0\).

The set \(\{c\in M:w(c^*c)<\infty\}\) is a left ideal. Its \(\sigma\)-weak closure is \(Mq\) with a projection~\(q\). It contains the \(b_j\), and so \(b_jq=b_j\) and \(bq=b\). In the left ideal there is an increasing net
\((u_i)\) with \(0\le u_i\le1\) and the supremum~\(q\). The projections \(e=1_{[1/2,1]}(u_i)\) satisfy \(e\le4u_i^2\), hence \(w(e)<\infty\), and \(q-e\le2(q-u_i)\). So there are projections \(e_n\le q\) with \(w(e_n)<\infty\) and
\(\tau(q-e_n)\le2^{-n}\). The projections \(g_n=\bigwedge_{k\ge n}e_k\) increase to \(q\), and \(w(g_n)<\infty\).

Let \(\delta>0\). We choose \(n_0\le n_1\le\cdots\) with \(\tau(q-g_{n_k})\le2^{-k}\delta\). After that we choose for every \(k\ge1\) an index \(j_k\) and a projection \(r_k\in M\) with
\[
\tau(1-r_k)\le2^{-k}\delta\qquad\text{and}\qquad\|r_k(b-b_{j_k})\|^2\,w(g_{n_k})\le2^{-k}.
\]
This is possible because \(\|b-b_j\|_2\to0\); one takes a spectral projection of \(|b-b_{j_k}|\). Let \(s\) be the largest projection in \(M\) that is orthogonal to \(l(b(q-g_{n_0}))\) and to the projections \(l(b_{j_k}(q-g_{n_k}))\) and
\(1-r_k\) for all \(k\ge1\). Since \(l(a(q-g))\) is equivalent to a subprojection of \(q-g\) for \(a\in M\), we have \(\tau(1-s)\le3\delta\). Moreover \(sb=sbg_{n_0}=sbg_{n_k}\) and \(sb_{j_k}=sb_{j_k}g_{n_k}\). So the elements
\(d_k=s(b-b_{j_k})=sr_k(b-b_{j_k})\) satisfy \(d_k=d_kg_{n_k}\). Hence \(d_k^*d_k\le\|d_k\|^2g_{n_k}\), and \(w(d_k^*d_k)\le2^{-k}\). For \(\eps>0\) we have
\[
bsb=(sb_{j_k}+d_k)^*(sb_{j_k}+d_k)\le(1+\eps)\,b_{j_k}sb_{j_k}+(1+\eps^{-1})\,d_k^*d_k ,
\]
and \(b_{j_k}sb_{j_k}\le x_{j_k}\). So \(w(bsb)\le1+\eps+(1+\eps^{-1})2^{-k}\). For \(k\to\infty\) and then \(\eps\to0\) we get \(bsb\in W\).

Let \(s_i\) be the projection \(s\) for \(\delta=2^{-i}\), and let \(t_n=\bigwedge_{i\ge n}s_i\). Then \(\tau(1-t_n)\le6\cdot2^{-n}\). The elements \(bt_nb\) belong to \(W\), because \(bt_nb\le bs_nb\), and they increase to \(b^2=x\). So \(x\in W\).

In general there is a family \((z_\alpha)\) of mutually orthogonal projections in the centre of \(M\) with the sum \(1\) such that every \(Mz_\alpha\) has a faithful normal tracial state. Let \(x\) belong to the \(\sigma\)-weak closure
of \(W\), and let \(z\) be the sum of finitely many of the~\(z_\alpha\). For \(y\in W\) we have \(zy\le y\), and so \(zy\in W\). Hence \(zx\) belongs to the closure of \(W\cap Mz\), and by the first case \(zx\in W\). These elements increase
to~\(x\). So \(x\in W\).
\end{proof}

\begin{remark}\label{r:atomic}
For direct products of matrix algebras Theorem~\ref{thm:D} is the result of Bikchentaev named in Section~\ref{sec:subadditive}. His proof uses \cite[Lemma~1]{Bik13}: if \(M\) has finite dimension, then every increasing function \(w\colon M_+\to[0,\infty]\) with \(w(\lambda x)\le\lambda w(x)\) for \(\lambda>1\) is lower semicontinuous.
The proof of the lemma uses that \(x_j\to x\) implies \(x\le\lambda x_j\) for \(\lambda>1\) and large~\(j\). This fails for projections of rank one in \(M_2(\CC)\), and the lemma fails there too. For let \(p\) be such a projection, and let \(w(x)=\infty\) if \(x\ge\eps p\) for some \(\eps>0\), and
\(w(x)=0\) otherwise. Then \(w(p)=\infty\), but \(w(p')=0\) for all other projections \(p'\) of rank one. This function is increasing and homogeneous, but not subadditive.

In the two cases for which the lemma is used it is right. Let \(M\) have finite dimension, and let \(x_j\to x\) in~\(M_+\). First let \(w\) be increasing, subadditive and homogeneous. Then the \(y\in M_+\) with \(w(y)<\infty\) are the positive elements of \(qMq\) for a projection \(q\) with
\(w(q)<\infty\). If \(w(x_j)\le1\) for all~\(j\), then \(x\in qMq\) and \(x\le x_j+\|x-x_j\|q\), and so \(w(x)\le1\). Now let \(w\) be as in the lemma, and let \(w(y^*y)=w(yy^*)\) for all \(y\in M\). Then \(w(uyu^*)=w(y)\) for \(y\in M_+\) and all unitaries \(u\in M\). In every matrix algebra
that is a summand of \(M\) the eigenvalues of \(x_j\), in decreasing order, converge to those of~\(x\). So for \(\lambda>1\) and large \(j\) there are unitaries \(u_j\in M\) with \(x\le\lambda u_jx_ju_j^*\), and hence \(w(x)\le\lambda w(x_j)\). The other steps of the two proofs are right.
\end{remark}

\section{Counterexamples}\label{sec:examples}

We construct the counterexamples as restrictions of the finite part of a normal operator valued weight to smaller subalgebras.

\begin{lemma}\label{l:restrict}
Let \(T\) be a normal operator valued weight from \(M\) to \(N\), and let \(\fn\) be a \(\sigma\)-weakly dense left ideal of \(M\) with \(\fn N\subseteq\fn\) such that \(T(b^*b)\in N_+\) for \(b\in\fn\). We suppose:
\begin{itemize}[leftmargin=1.6em]
\item[\textup{(\(\ast\))}] If \(b\in M\) and \(T(b^*b)\in N_+\), and if \((r_i)\) is an increasing net in \(M\) with \(0\le r_i\le1\) and \(r_ib\in\fn\) for all \(i\), whose supremum is the
projection onto the closure of the range of \(b\), then \(b\in\fn\).
\end{itemize}
Then \(\fm=\lin\fn^*\fn\) is a \(\sigma\)-weakly dense \(*\)-subalgebra of \(M\) with \(\fm_+=\{b^*b:b\in\fn\}\) and \(N\fm N\subseteq\fm\), and the restriction \(S\) of \(\dot T\) to \(\fm\) has the properties \ref{P1}
and~\ref{P2}.
\end{lemma}

\begin{proof}
Let \(b_1,b_2\in\fn\) and \(c=b_1^*b_1+b_2^*b_2\). Then \(b_j=v_jc^{1/2}\) with elements \(v_j\in M\) for which \(v_1^*v_1+v_2^*v_2\) is the support of~\(c\), and so \(c^{1/2}=v_1^*b_1+v_2^*b_2\in\fn\). If \(0\le x\le c\), then \(x^{1/2}\in Mc^{1/2}\subseteq\fn\). So the elements \(b^*b\) with \(b\in\fn\) form a hereditary convex cone, and as for weights it follows that \(\fm\) is a \(*\)-subalgebra with \(\fm_+=\{b^*b:b\in\fn\}\). It is dense, because \(\fn\) is dense. The property \ref{P1} is clear. Let \((x_i)\) be a net as in \ref{P2} with the
supremum \(x\), and let \(b=x^{1/2}\). Since \(T\) is normal, \(T(x)=\sup_iS(x_i)\) is bounded. We have \(x_i=br_ib\), where the elements \(r_i\in M\) with \(0\le r_i\le1\) increase to the support of~\(b\). Then
\(r_i^{1/2}b=v_ix_i^{1/2}\) with \(v_i\in M\), and \(x_i^{1/2}\in\fn\). So \(r_ib\in\fn\). By (\(\ast\)) \(b\in\fn\). Hence \(x\in\fm\) and \(S(x)=T(x)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}~\ref{C2}]
Let \(M\) be a von Neumann algebra that is not finite. It is the direct sum of an algebra \(M_0\) and a properly infinite algebra \(M_1\ne0\). If there is an example for \(M_1\) with a
subalgebra \(N_1\) and a map \(S_1\), then \(N=M_0\oplus N_1\) and \(S(x_0\oplus x_1)=x_0\oplus S_1(x_1)\) are an example for~\(M\). Since \(M_1\) is properly infinite, it is isomorphic to
\(M_1\vnt B(\ell^2)\). So we may suppose that \(M=M_1\vnt B(\ell^2)\), where \(M_1\) acts on a Hilbert space \(K\ne0\) and \(M\) acts on \(H=K\otimes\ell^2\).

Let \(N=1\otimes\ell^\infty\), let \(\xi\in K\) be a unit vector, and let \(\xi_n=n\,\xi\otimes\delta_n\). The extended positive part of \(\ell^\infty\) is the set of all sequences in \([0,\infty]\), and
\[
T(x)=(\langle x\xi_n,\xi_n\rangle)_{n\ge1}
\]
is a normal operator valued weight from \(M\) to~\(N\). Let \(\fn\) be the set of all \(b\in M\) for which the vectors \(b\xi_n\) are bounded and converge weakly to~\(0\). This is a left ideal, because bounded
operators are weakly continuous. For \(a\in N\) the vector \(a\xi_n\) is a multiple of \(\xi_n\) with a bounded factor, and so \(\fn N\subseteq\fn\). Let \(f_k\in N\) be the projection onto the
span of \(K\otimes\delta_1,\dots,K\otimes\delta_k\). Then \(Mf_k\subseteq\fn\), because \(f_k\xi_n=0\) for \(n>k\). So \(\fn\) is dense.

We verify (\(\ast\)). Let \(\|T(b^*b)\|\le c^2\), that is, \(\|b\xi_n\|\le c\) for all~\(n\). Let \(r_ib\in\fn\), and let \(r_i\) increase to the projection \(e\) onto the closure of~\(bH\). For \(\zeta\in H\) we have
\[
\langle b\xi_n,\zeta\rangle=\langle b\xi_n,e\zeta\rangle=\langle r_ib\xi_n,\zeta\rangle+\langle b\xi_n,(e-r_i)\zeta\rangle .
\]
For a fixed \(i\) the first term tends to \(0\) for \(n\to\infty\), and the second is at most \(c\,\|(e-r_i)\zeta\|\). Since \(r_i\to e\) strongly, \(\langle b\xi_n,\zeta\rangle\to0\). So \(b\in\fn\).

Now let \(S\) be the map of Lemma~\ref{l:restrict}, and let \(b_0=1\otimes\sum_n\frac1n\langle\,\cdot\,,\delta_n\rangle\delta_1\). This is an element of \(M\) with \(b_0\xi_n=\xi\otimes\delta_1\) for all~\(n\). So \(b_0\notin\fn\), but
\(b_0f_k\in\fn\). Let \(x_0=b_0^*b_0\). We have \(f_kx_0f_k\in\fm\) and \(S(f_kx_0f_k)=T(f_kx_0f_k)=f_k\). So \(x_0\in\fm_E\) by Theorem~\ref{thm:A}~\ref{A3}. If \(x_0\) belonged to \(\fm\), then we would have
\(x_0=b^*b\) with \(b\in\fn\) and \(b_0=vb\) with \(v\in M\), and \(b_0\) would belong to~\(\fn\). So \(x_0\notin\fm\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}~\ref{C3}]
Let \(N\) have infinite dimension. Then \(N\) contains a sequence \((e_k)\) of mutually orthogonal projections \(e_k\ne0\), and we can choose them such that \(e_k\) is the support of a normal state~\(\omega_k\). Let
\((H,\pi,\zeta_0)\) be the GNS representation of the normal state \(\omega=\sum_k2^{-k}\omega_k\). There is a projection \(z\) in the centre of \(N\) such that \(\pi\) is an isomorphism of \(Nz\) onto \(\pi(N)\) and \(0\)
on \(N(1-z)\). We embed \(N\) into \(B(H)\oplus N(1-z)\) by \(x\mapsto\pi(x)\oplus x(1-z)\). As in the last proof it is enough to find an example for the subalgebra \(\pi(N)\) of \(B(H)\); on
\(N(1-z)\) we take the identity map.

So let \(N\) act on \(H\) with a cyclic vector \(\zeta_0\), let \(q\in N\) be the support of the functional \(\langle\,\cdot\,\zeta_0,\zeta_0\rangle\) on \(N\), and let \((p_n)\) be an increasing sequence of projections
\(p_n\ne q\) in \(N\) with the supremum~\(q\). (In the situation above \(q=\sum_k\pi(e_k)\) and \(p_n=\pi(e_1)+\dots+\pi(e_n)\).) Let \(M=B(H)\). The projection \(q\) is the projection onto the closure
of~\(N'\zeta_0\), and \(y\zeta_0=0\) for \(y\in N'\) only if \(y=0\).

\emph{An operator valued weight.} Let \(L\) be a subspace of \(N'\zeta_0\) of finite dimension, and let \(y_1,\dots,y_l\) be the elements of \(N'\) for which the vectors \(y_j\zeta_0\) form an orthonormal basis
of~\(L\). For \(x\in M_+\) let \(T_L(x)=\sum_jy_jxy_j^*\). This does not depend on the choice of the basis, and it increases with~\(L\). We have \(T_L(a^*xa)=a^*T_L(x)a\) for \(a\in N\), and
\(uT_L(x)u^*=T_{uL}(x)\) for every unitary \(u\in N'\). So \(T(x)=\sup_LT_L(x)\) is an element of the extended positive part of \(B(H)\) that is invariant under the unitary elements of~\(N'\), and by
\cite[Proposition~1.9]{Haa79a} it belongs to~\(\hat N_+\). Hence \(T\) is a normal operator valued weight from \(M\) to~\(N\). It is the operator valued weight that Connes attaches to the faithful functional
\(y\mapsto\langle y\zeta_0,\zeta_0\rangle\) on~\(N'\) \cite[Corollary~16]{Con80}; see also \cite[Theorem~6.13]{Haa79b} and \cite[Corollary~IX.4.25]{Tak03}.

For \(\eta\in H\) let \(\theta_\eta=\langle\,\cdot\,,\eta\rangle\eta\). The map \(a\mapsto a\zeta_0\) is injective on \(Nq\), because \(a\zeta_0=0\) implies \(ay\zeta_0=0\) for \(y\in N'\). We show that
\begin{equation}\label{e:rankone}
\text{\(T(\theta_\eta)\) is bounded if and only if \(\eta=a\zeta_0\) with an \(a\in Nq\), and then \(T(\theta_\eta)=aa^*\).}
\end{equation}
Let \(\eta=a\zeta_0\) with \(a\in Nq\), and let \(P_L\) be the projection onto~\(L\). For \(\zeta\in H\)
\[
\langle T_L(\theta_\eta)\zeta,\zeta\rangle=\sum_j|\langle y_ja\zeta_0,\zeta\rangle|^2=\sum_j|\langle y_j\zeta_0,a^*\zeta\rangle|^2=\|P_La^*\zeta\|^2 .
\]
The supremum over all \(L\) is \(\|qa^*\zeta\|^2=\|a^*\zeta\|^2\). Conversely let \(T(\theta_\eta)\le c^2\). If \(y\in N'\) and \(\|y\zeta_0\|=1\), then \(|\langle y\eta,\zeta\rangle|^2\le c^2\|\zeta\|^2\) for \(\zeta\in H\), as
we see from the space \(L=\CC y\zeta_0\). So \(\|y\eta\|\le c\,\|y\zeta_0\|\) for all \(y\in N'\). Hence there is a bounded operator \(a\) on \(H\) with \(ay\zeta_0=y\eta\) for \(y\in N'\) and \(a(1-q)=0\). It
commutes with \(N'\), and so \(a\in Nq\) and \(a\zeta_0=\eta\).

\emph{The left ideal.} Let \(\cK\) be the set of all \(a\in Nq\) with \(\|a(q-p_n)\|\to0\). This is a left ideal of \(N\) that is closed in the norm. It contains the \(p_n\), but not \(q\), because \(\|q-p_n\|=1\).
Let \(D=\cK\zeta_0\). Then \(ND\subseteq D\), and \(D\) is dense in \(H\), because \(ap_n\zeta_0\to a\zeta_0\) for \(a\in N\). Let
\[
\fn=\{b\in M:T(b^*b)\in N_+,\ b^*H\subseteq D\}.
\]
This is a left ideal of \(M\) with \(\fn N\subseteq\fn\). It contains the operators \(\langle\,\cdot\,,\eta\rangle\zeta\) with \(\eta\in D\) and \(\zeta\in H\), and so it is dense.

We verify (\(\ast\)). Let \(T(b^*b)\le c^2\), let \(r_ib\in\fn\), let \(r_i\) increase to the projection \(e\) onto the closure of \(bH\), and let \(\zeta\in H\). Since \(\theta_{b^*\zeta}=b^*\theta_\zeta b\le\|\zeta\|^2b^*b\), we have
\(b^*\zeta=a\zeta_0\) with an \(a\in Nq\) by~\eqref{e:rankone}. We have \(b^*r_i\zeta=(r_ib)^*\zeta\in D\), and so \(b^*r_i\zeta=a_i\zeta_0\) with \(a_i\in\cK\). Then
\((a-a_i)\zeta_0=b^*(e-r_i)\zeta\), and by \eqref{e:rankone}
\[
\|a-a_i\|^2=\|T(\theta_{b^*(e-r_i)\zeta})\|\le\|(e-r_i)\zeta\|^2\,c^2\to0 .
\]
So \(a\in\cK\) and \(b^*\zeta\in D\). Hence \(b\in\fn\).

Now let \(S\) be the map of Lemma~\ref{l:restrict}. Let \(b_0=\langle\,\cdot\,,\zeta_0\rangle\zeta\) with a unit vector \(\zeta\), and let \(f_n=1-q+p_n\). Then \(b_0^*H=\CC\zeta_0\). If \(a\in Nq\) and \(a\zeta_0=\zeta_0\), then
\(a=q\notin\cK\). So \(\zeta_0\notin D\) and \(b_0\notin\fn\). But \((b_0f_n)^*H=\CC p_n\zeta_0\subseteq D\), and so \(b_0f_n\in\fn\). For \(x_0=b_0^*b_0=\theta_{\zeta_0}\) we get
\(f_nx_0f_n\in\fm\) and \(S(f_nx_0f_n)=T(\theta_{p_n\zeta_0})=p_n\), and the projections \(f_n\) increase to~\(1\). So \(x_0\in\fm_E\) by Theorem~\ref{thm:A}~\ref{A3}, and \(x_0\notin\fm\) as in the last proof.
\end{proof}

For \(N=\ell^\infty\), acting on \(\ell^2\), and the vector \(\zeta_0=\sum_n\frac1n\delta_n\) the last example is the example of Section~\ref{sec:intro}: here \(\cK\) is the space of the sequences
that converge to \(0\), and \(D\) consists of the vectors \(\eta\) with \(n\langle\eta,\delta_n\rangle\to0\). For \(N=B(K)\) with a separable space \(K\) of infinite dimension one can take for \(\cK\) the
algebra of the compact operators on~\(K\).


\begin{thebibliography}{99}

\bibitem{Bik11}
A. M. Bikchentaev, \emph{The Haagerup problem on subadditive weights on \(W^*\)-algebras} (in Russian), Izv. Vyssh. Uchebn. Zaved. Mat. 2011, no.~10, 94--98; English translation in Russian Math. (Iz. VUZ) \textbf{55} (2011), no.~10, 82--85,
\href{https://doi.org/10.3103/S1066369X11100112}{doi:10.3103/S1066369X11100112}.

\bibitem{Bik13}
A. M. Bikchentaev, \emph{The Haagerup problem on subadditive weights on \(W^*\)-algebras. II} (in Russian), Izv. Vyssh. Uchebn. Zaved. Mat. 2013, no.~12, 72--76 (we cite these pages); English translation in Russian Math. (Iz. VUZ) \textbf{57} (2013), no.~12, 66--69,
\href{https://doi.org/10.3103/S1066369X13120074}{doi:10.3103/S1066369X13120074}.

\bibitem{BC26}
D. P. Blecher and I. Choi, \emph{A solution to Haagerup's problem: Normality of weights is commutatively determined}, preprint, 2026, \href{https://arxiv.org/abs/2610.35774}{arXiv:2610.35774}.

\bibitem{Cho26}
I. Choi, \emph{A solution to Haagerup's problem and positive Hahn--Banach separation theorems in operator algebras}, J. Funct. Anal. \textbf{290} (2026), no.~2, 111228,
\href{https://doi.org/10.1016/j.jfa.2025.111228}{doi:10.1016/j.jfa.2025.111228}.

\bibitem{CJ26}
I. Choi and S. Jo, \emph{A counterexample to Haagerup's problem on subadditive weights}, preprint, 2026, \href{https://arxiv.org/abs/2608.23896}{arXiv:2608.23896}.

\bibitem{MT26}
Claude Opus 5.6 (Anthropic) at effort max, \emph{Modular theory and noncommutative integration}, second book of the reference \emph{Operator algebras}, December 2026,
\url{https://github.com/KokunoYumeto/operator-algebras-reference}.

\bibitem{Con73}
A. Connes, \emph{Sur le th\'eor\`eme de Radon--Nikodym pour les poids normaux fid\`eles semi-finis}, Bull. Sci. Math. (2) \textbf{97} (1973), 253--258.

\bibitem{Con80}
A. Connes, \emph{On the spatial theory of von Neumann algebras}, J. Funct. Anal. \textbf{35} (1980), no.~2, 153--164,
\href{https://doi.org/10.1016/0022-1236(80)90002-6}{doi:10.1016/0022-1236(80)90002-6}.

\bibitem{FT99}
T. Falcone and M. Takesaki, \emph{Operator valued weights without structure theory}, Trans. Amer. Math. Soc. \textbf{351} (1999), no.~1, 323--341,
\href{https://doi.org/10.1090/S0002-9947-99-02028-0}{doi:10.1090/S0002-9947-99-02028-0}.

\bibitem{Haa75}
U. Haagerup, \emph{Normal weights on \(W^*\)-algebras}, J. Funct. Anal. \textbf{19} (1975), no.~3, 302--317,
\href{https://doi.org/10.1016/0022-1236(75)90060-9}{doi:10.1016/0022-1236(75)90060-9}.

\bibitem{Haa79a}
U. Haagerup, \emph{Operator valued weights in von Neumann algebras, I}, J. Funct. Anal. \textbf{32} (1979), no.~2, 175--206,
\href{https://doi.org/10.1016/0022-1236(79)90053-3}{doi:10.1016/0022-1236(79)90053-3}.

\bibitem{Haa79b}
U. Haagerup, \emph{Operator valued weights in von Neumann algebras, II}, J. Funct. Anal. \textbf{33} (1979), no.~3, 339--361,
\href{https://doi.org/10.1016/0022-1236(79)90072-7}{doi:10.1016/0022-1236(79)90072-7}.

\bibitem{Kad56}
R. V. Kadison, \emph{Operator algebras with a faithful weakly-closed representation}, Ann. of Math. (2) \textbf{64} (1956), no.~1, 175--181,
\href{https://doi.org/10.2307/1969954}{doi:10.2307/1969954}.

\bibitem{PT73}
G. K. Pedersen and M. Takesaki, \emph{The Radon--Nikodym theorem for von Neumann algebras}, Acta Math. \textbf{130} (1973), 53--87,
\href{https://doi.org/10.1007/BF02392262}{doi:10.1007/BF02392262}.

\bibitem{Str20}
\c{S}. V. Str\u{a}til\u{a}, \emph{Modular theory in operator algebras}, second edition, Cambridge University Press, 2020,
\href{https://doi.org/10.1017/9781108489607}{doi:10.1017/9781108489607}.

\bibitem{Tak03}
M. Takesaki, \emph{Theory of operator algebras. II}, Encyclopaedia of Mathematical Sciences \textbf{125}, Springer, Berlin, 2003,
\href{https://doi.org/10.1007/978-3-662-10451-4}{doi:10.1007/978-3-662-10451-4}.

\bibitem{vD81}
A. van Daele, \emph{Two weights with orthogonal supports but equal on a dense \(*\)-subalgebra}, Bull. Amer. Math. Soc. (N.S.) \textbf{5} (1981), no.~2, 179--181,
\href{https://doi.org/10.1090/S0273-0979-1981-14938-7}{doi:10.1090/S0273-0979-1981-14938-7}.

\bibitem{Zsi22}
L. Zsid\'o, \emph{On the equality of operator valued weights}, J. Funct. Anal. \textbf{282} (2022), no.~9, 109416,
\href{https://doi.org/10.1016/j.jfa.2022.109416}{doi:10.1016/j.jfa.2022.109416}, \href{https://arxiv.org/abs/2201.05681}{arXiv:2201.05681}.

\end{thebibliography}
\end{document}